\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={The Generalized Morris Game is PSPACE-hard},pdfauthor={Yan Ru Pei},pdfkeywords={computational complexity, Nine Men's Morris, Morris games, Generalized Morris Game, PSPACE-hardness, generalized geography, combinatorial games, two-player games, planar graphs, orthogonal grid drawing}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\EXPTIME}{\mathsf{EXPTIME}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{co\text{-}NP}}
\newcommand{\Prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\Dec}{\mathrm{Dec}}
\newcommand{\bd}{\mathbf d}
\newcommand{\bn}{\mathbf n}
\newcommand{\bfv}{\mathbf f}
\newcommand{\bev}{\mathbf e}
\newcommand{\pt}[2]{\langle #1,#2\rangle}
\newcommand{\Brd}{M(D,s)}
\newcommand{\mv}{\to}

\definecolor{redst}{RGB}{165,25,25}
\definecolor{bluest}{RGB}{150,190,240}
\tikzset{
 st/.style={circle,draw=black,line width=0.45pt,minimum size=7.5pt,inner sep=0pt},
 rs/.style={st,fill=redst},
 bs/.style={st,fill=bluest},
 wl/.style={rectangle,draw=black,line width=0.45pt,minimum size=6.5pt,inner sep=0pt},
 rw/.style={wl,fill=redst},
 bw/.style={wl,fill=bluest},
 ho/.style={st,fill=gray!35},
 lab/.style={font=\scriptsize,inner sep=1.2pt},
 hl/.style={line width=6.5pt,yellow!55,line cap=round}
}

\title{The Generalized Morris Game is PSPACE-hard}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 30, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24705113}{DOI 10.5281/zenodo.24705113}}}

\begin{document}
\maketitle

\begin{abstract}
Leucci and Piccirilli defined the Generalized Morris Game, Nine Men's Morris played from an arbitrary configuration on a graph with a planar straight-line embedding whose mills are the collinear paths of three vertices, and proved that deciding whether a given player can force a win is $\NP$-hard and $\coNP$-hard; the problem is in $\EXPTIME$, and they asked whether it is $\PSPACE$-complete or $\EXPTIME$-complete. We prove that it is $\PSPACE$-hard, both for the next player to move and for the second player to move, under all the restrictions of their theorem: the graph is connected and bipartite and has a planar rectilinear embedding in which every vertex has degree $2$, $3$ or $4$ and the two edges at every vertex of degree $2$ are orthogonal. In our instances no stone remains to be placed and exactly one vertex is empty. The same holds when every path of three vertices counts as a mill, and hence on graphs without an embedding. In every constructed instance one of the two players can force a win within a number of moves linear in the size of the board, without flying and without repeating a board, so deciding whether a player can avoid losing is $\PSPACE$-hard as well, and the answers do not change under rules that draw a game when a configuration or a board repeats. The reduction is from generalized geography on planar bipartite graphs of maximum degree $3$, which Lichtenstein and Sipser proved $\PSPACE$-complete. On a bipartite board with one empty vertex every stone moves at most once before the first mill, so play is a geography game; one designated collinear triple in each arc makes the arcs one-way, since a player who enters an arc from its head loses, either by being blocked or because the opponent closes a mill, which then wins through Leucci and Piccirilli's punisher gadget. The proof uses the rule that a player without a legal move loses. It does not depend on whether removal is compulsory or whether a stone in a mill may be removed when all the opponent's stones are in mills, and it does not cover rules that draw a game after a fixed number of moves without a capture. On the constructed instances the problem is in $\PSPACE$. We show that on bipartite boards with one empty vertex the play before the first mill is short, so $\EXPTIME$-hardness must come from positions with several empty vertices, and we discuss what such a reduction must overcome.
\end{abstract}

\section{Introduction}\label{sec:intro}

Morris games are played on a board of points joined by segments. Each player first places stones on empty points and then slides them along segments to empty neighbouring points; a player left with three stones may fly a stone to any empty point. Three stones of one player on three consecutive points of a straight line form a \emph{mill}, and a player who closes a mill removes a stone of the opponent. A player with fewer than three stones, or without a legal move, loses \cite[pp.~102--103]{gas96}. Gasser solved Nine Men's Morris and showed ``that the value of the initial position is a draw'' \cite[p.~101]{gas96}. Demaine and Hearn listed Nine Men's Morris among the ``games and puzzles whose complexities remain unstudied, to our knowledge'' \cite[\S7]{dh09}.

Leucci and Piccirilli \cite{lp26} introduced the \emph{Generalized Morris Game} (GMG), played from an arbitrary configuration on a graph with a planar straight-line embedding, and proved:
\begin{quote}
``Given a configuration of GMG, deciding whether the next player to move (resp.\ the second player to move) has a winning strategy is NP-hard and co-NP-hard, even if the graph is connected, bipartite, admits a planar rectilinear embedding with vertex degrees between 2 and 4, and all vertices with degree 2 have two incident orthogonal edges. The above result also holds when mills are not required to be collinear.'' \cite[Thm.~1, p.~12]{lp26}
\end{quote}
The number of configurations is at most exponential in the size of the input, so retrograde analysis places GMG in $\EXPTIME$ \cite[\S4]{lp26}. Leucci and Piccirilli conclude: ``It would therefore be interesting to narrow this complexity gap, e.g., by showing that GMG is PSPACE-complete or EXPTIME-complete'' \cite[\S4, p.~12]{lp26}. We prove the lower bound of the first alternative. The decision problems and the variants named below are defined in Section~\ref{sec:rules}; reductions are polynomial-time many-one reductions.

\begin{theorem}\label{thm:main}
\Prob{GMG-Win} is $\PSPACE$-hard, both when $p^*$ is the next player to move and when $p^*$ is the second player to move. This holds even for configurations in which no stone is in hand and exactly one vertex is empty, on graphs that are connected and bipartite and are given with a planar rectilinear embedding in which every vertex has degree $2$, $3$ or $4$ and the two edges at every vertex of degree $2$ are orthogonal. The same holds for the variant GMG-NC, in which every path of three vertices is a mill, and hence for the variants GMG-G and GMG-L.
\end{theorem}

\begin{theorem}\label{thm:robust}
On the instances of Theorem~\ref{thm:main}, exactly one of the two players can force a win, and that player has a strategy that wins within $O(|V|)$ moves against every play of the opponent, along which no player ever flies and no board repeats. Consequently:
\begin{enumerate}[label=(\alph*),nosep]
\item \Prob{GMG-NotLose} is $\PSPACE$-hard on the same instances, for both choices of $p^*$;
\item on these instances \Prob{GMG-Win} and \Prob{GMG-NotLose} have the same answers under any rule that ends the game in a draw at the first or the third occurrence of a configuration, or of a board;
\item they also have the same answers if removal after a mill is optional, and if a stone that lies in a mill can never be removed.
\end{enumerate}
\end{theorem}

\paragraph{The reduction.} We reduce from generalized geography on planar bipartite digraphs of maximum degree $3$, which Lichtenstein and Sipser proved $\PSPACE$-complete \cite{ls80}. Our boards have no stones in hand and exactly one empty vertex, the \emph{hole}. Every move then slides a stone into the hole, and the hole moves to the other side of the bipartition. If Red's stones stand on one side and Blue's on the other, a parity argument shows that before the first mill no stone moves twice (Lemma~\ref{lem:regime}): the walk of the hole is a geography game in which each vertex of the digraph is a vertex of the board and each arc a path. Stones of the wrong colour for their side, the \emph{walls}, can never move and confine the play. Each arc carries a tile with one designated collinear triple, and a player who enters an arc from its head loses: if it is Blue, Red completes the triple (Lemma~\ref{lem:rev}), and if it is Red, Blue answers so that Red is left without a legal move. A single Red mill decides the game through the punisher gadget of Leucci and Piccirilli: Red removes a Blue lock stone, after which each Red move closes a mill and removes a Blue stone, until Blue is left with four blocked stones (Proposition~\ref{prop:punisher}). Under GMG, Blue never closes a mill; under GMG-NC, Blue can close one only after Red has moved one particular stone of a tile, which Red's winning strategy never does and Blue's winning strategy answers without a mill.

\paragraph{Credits.} Generalized geography and its $\PSPACE$-completeness on planar bipartite graphs of maximum degree $3$ are Lichtenstein and Sipser's \cite{ls80}. The flip-flop and impasse parts of the punisher, and the idea that a single mill of one player decides the game, are Leucci and Piccirilli's \cite[\S3.2, Fig.~6]{lp26}; our wall squares are their degree gadget \cite[\S3.4, Fig.~10(b)]{lp26}, filled with stones. The orthogonal grid drawing used in Section~\ref{sec:embed} is due to Tamassia and Tollis \cite{tt89}, as stated in \cite[Thm.~7.3]{dg13}, and the planar embedding it starts from is computed by the algorithms of \cite{ht74,mm96} (see \cite[\S\S1.4, 1.6]{pat13}). New here are the single-hole regime, the two arc tiles and the analysis of their lines, the square-chain buffer that connects the punisher, and an analysis of the punisher that covers both mill rules and both clauses on removing stones from mills.

\paragraph{Scope.} We do not show that GMG is in $\PSPACE$, nor that it is $\EXPTIME$-hard. On our instances the winner is the winner of a geography game, so the problem restricted to them is in $\PSPACE$. Section~\ref{sec:exptime} shows that on any bipartite board with one empty vertex, no stones in hand and more than three stones of each colour, the play before the first mill has fewer than $|V|$ moves, so $\EXPTIME$-hardness must come from positions with several empty vertices, and lists what a reduction of that kind must overcome. The proof needs the rule that a player without a legal move loses, and it does not cover rules that draw a game after a fixed number of moves without a capture (Section~\ref{sec:readings}).

\paragraph{Organization.} Section~\ref{sec:rules} gives the rules and the decision problems, Section~\ref{sec:gg} generalized geography, Section~\ref{sec:regime} the single-hole regime, Section~\ref{sec:board} the board, Section~\ref{sec:lines} the lines that can become monochromatic, Section~\ref{sec:arcs} the play along an arc, Section~\ref{sec:punisher} the punisher, Section~\ref{sec:proof} the proofs of Theorems~\ref{thm:main} and~\ref{thm:robust}, Section~\ref{sec:embed} the embedding, and Section~\ref{sec:exptime} what $\EXPTIME$-hardness would need. Appendix~\ref{app:checks} lists computer checks; the proofs do not depend on them.

\section{Rules and decision problems}\label{sec:rules}

\subsection{The Generalized Morris Game}\label{sec:gmg}

We follow \cite[\S2, pp.~3--4]{lp26}. The board is an undirected graph $G=(V,E)$ with a planar straight-line embedding. A configuration is a quintuple $\langle B,R,b,r,p\rangle$: $B,R\subseteq V$ are the disjoint sets of vertices that carry Blue and Red stones, $b$ and $r$ are the numbers of Blue and Red stones still to be placed, and $p\in\{\mathrm{Blue},\mathrm{Red}\}$ is the player to move; the other vertices are \emph{empty}. A move of Blue (Red is symmetric) is: if $b>0$, a \emph{placement} of a stone on an empty vertex; if $b=0$ and $|B|>3$, a \emph{slide} of a Blue stone along an edge to an empty vertex; if $b=0$ and $|B|=3$, a \emph{flight} of a Blue stone to any empty vertex. There is no pass. A mill is ``a simple path $\pi=\langle u,v,w\rangle$ of length two in $G$, such that $u$, $v$, and $w$ are collinear in the embedding of $G$ and are occupied by stones of the same color'' \cite[p.~3]{lp26}. We call a simple path of length two that can be a mill a \emph{line}, so in GMG the lines are the collinear paths of length two, and we call a line \emph{Red} (\emph{Blue}) when its three vertices carry Red (Blue) stones. A move \emph{closes a mill} if the vertex it places or moves a stone to lies, after the move, on a line of the mover's colour. If Blue's move closes at least one mill, Blue removes one Red stone; a Red stone that lies on a Red line may be removed only if every Red stone lies on a Red line \cite[p.~3]{lp26}. Then the turn passes. A configuration with $p=\mathrm{Red}$ is won by Blue if $r=0$ and $|R|<3$, or if Red has no legal move \cite[p.~3]{lp26}; symmetrically for Red.

\begin{definition}\label{def:problems}
\Prob{GMG-Win} \cite[p.~3]{lp26}. Input: a graph $G$ with a planar straight-line embedding (rational coordinates), a configuration $C$ and a player $p^*$. Question: can $p^*$ force a win from $C$, that is, does $p^*$ have a strategy that reaches a configuration won by $p^*$ after finitely many moves against every play of the opponent? An infinite play is not a win for either player. \Prob{GMG-NotLose}: the same input; can $p^*$ play so that no configuration won by the opponent is ever reached? It is the complement of \Prob{GMG-Win} for the other player. The \emph{next player to move} is $p^*=p$, the \emph{second player to move} is $p^*\neq p$.
\end{definition}

\subsection{Mill rules}\label{sec:variants}

Leucci and Piccirilli also consider the variant in which ``a mill consists of any path of three vertices all occupied by stones of the same color'' \cite[\S3.4, p.~10]{lp26}, and observe that it is a special case of the game in which the geometric aspect is removed altogether. We name the variants as follows; each has its \Prob{Win} and \Prob{NotLose} problems.
\begin{itemize}[nosep]
\item GMG-NC: the input of GMG; every simple path of length two is a line.
\item GMG-G: an arbitrary graph without an embedding; every simple path of length two is a line.
\item GMG-L: an arbitrary graph together with a list of simple paths of length two, the lines.
\end{itemize}
Every GMG-NC instance is a GMG-G instance, and GMG and GMG-G are special cases of GMG-L. So hardness for GMG-NC gives hardness for GMG-G and GMG-L, and hardness for GMG gives hardness for GMG-L. Nothing transfers between GMG and GMG-NC: on the same embedded graph their lines differ.

\subsection{Rule readings}\label{sec:readings}

Morris rulesets differ in several points; Gasser names two that are debated and fixes them for his solution \cite[p.~103]{gas96}. The proof of Theorem~\ref{thm:main} uses only slides, the closing of a mill with the removal of one stone, and the loss of a player who is to move and has no legal move. The last is the second winning condition of GMG; Gasser states it as ``A player who cannot make a legal move loses'' \cite[p.~103]{gas96}. The proof is indifferent to the following points (Section~\ref{sec:proof}):
\begin{itemize}[nosep]
\item whether removal after a mill is compulsory or optional;
\item whether a stone in a mill may be removed when all the opponent's stones are in mills (as in GMG) or never;
\item the rule of some rulesets that a placement closing two mills removes two stones (no placement occurs);
\item loss by material and stones in hand (none are in hand, and no player drops below four stones before the game is decided), and the Lasker rule that allows slides while stones remain in hand;
\item flying, and rules without flying (no player is reduced to three stones);
\item what happens when a mill is closed while the opponent has no stone on the board (this never arises);
\item draws at the first or third occurrence of a configuration or of a board.
\end{itemize}
The proof does not cover rules that end a game in a draw after a fixed number of moves without a removal: before the first removal our instances can require more quiet moves than any fixed bound.

\section{Generalized geography}\label{sec:gg}

Lichtenstein and Sipser define: ``Generalized geography (GG) is a game played by two players on the nodes of a directed graph. Play begins when the first player puts a marker on a distinguished node. In subsequent turns, players alternately place a marker on any unmarked node $q$ such that there is a directed arc from the last node played to $q$. The first player who cannot move loses.'' \cite[Def.~3, p.~394]{ls80}. Their Corollary to Theorem~3 states that ``GG is Pspace complete even when played on planar bipartite graphs with maximum degree 3'' \cite[p.~396]{ls80}. Bipartite refers to the underlying undirected graph. The printed statement does not define the degree of a vertex of a digraph; we read it in the standard way as in-degree plus out-degree, which matches the proof, where ``Nodes of indegree greater than 2 are replaced by chains'' and ``fan-out is handled in a similar manner'' \cite[p.~396]{ls80}.

\paragraph{Token form.} After the forced first placement, a token stands on the distinguished node $s$, the set $S$ of marked vertices is $\{s\}$, and the players alternately move the token along an arc to an unmarked vertex, which becomes marked; a player who cannot move loses. Call the player who moves the token off $s$ the \emph{mover}; the mover is the source's second player. Geography is finite and determined, so ``does the mover win?'' is the complement of the problem of the Corollary, and both problems are $\PSPACE$-complete on the class of the Corollary.

\paragraph{Normal instances.} An instance $(D,s)$ is \emph{normal} if the underlying graph of $D$ is planar and bipartite, every vertex has degree at most $3$, every vertex is reachable from $s$, no arc enters $s$, and $s$ has out-degree $1$ or $2$.

\begin{lemma}\label{lem:normal}
From an instance $(D,s)$ of the class of the Corollary one computes in polynomial time either the winner or a normal instance with the same winner.
\end{lemma}

\begin{proof}
Delete the vertices not reachable from $s$, which are never visited, and the arcs entering $s$, which can never be used since $s$ is marked from the start. If $s$ now has out-degree $0$, the mover loses. If $s$ has out-degree $3$, with arcs to $y_1,y_2,y_3$, add two new vertices $t,s'$ and replace the arcs $s\mv y_2$, $s\mv y_3$ by $s\mv t$, $t\mv s'$, $s'\mv y_2$, $s'\mv y_3$. In a planar embedding any two of the three arcs at $s$ are consecutive around $s$, so the new graph is planar; $s'$ lies on the side of $s$ and $t$ on the other side, so it is bipartite; the new degrees are $2$ ($s$), $2$ ($t$) and $3$ ($s'$). The mover chooses $y_1$ or $t$; at $t$ the opponent has the single move to $s'$, which no other arc enters; at $s'$ the mover chooses $y_2$ or $y_3$. So the mover chooses among $y_1,y_2,y_3$, after which the opponent is to move as before, and $t,s'$ are never entered again.
\end{proof}

In a normal instance the underlying graph is connected. Let $V_\cA$ be the side of $s$ and $V_\cB$ the other side; the mover moves the token exactly when it stands on $V_\cA$. A \emph{history} is a directed path $\pi=(v_0=s,v_1,\dots,v_t)$; write $x(\pi)=v_t$ and $S(\pi)=\{v_0,\dots,v_t\}$, and say that a player \emph{wins GG from $\pi$} if that player wins the token game with the token on $x(\pi)$ and the marked set $S(\pi)$.

\section{The single-hole regime}\label{sec:regime}

Let the board be bipartite with classes $\cA$ and $\cB$. A \emph{single-hole position} has no stones in hand, more than three stones of each colour, and exactly one empty vertex, the \emph{hole}. In it every legal move is a slide into the hole.

Let $P_0$ be a single-hole position with Blue to move, whose hole $h_0$ lies in $\cA$, together with a set of \emph{regular} vertices and a set of \emph{walls} such that: $h_0$ is regular; every other regular vertex carries Red if it is in $\cA$ and Blue if it is in $\cB$; every wall carries Blue if it is in $\cA$ and Red if it is in $\cB$; and every neighbour of a regular vertex is regular or a wall. In a position reached from $P_0$, a regular vertex is \emph{original} if it carries its stone of $P_0$, and \emph{filled} if it carries a Blue stone in $\cA$ or a Red stone in $\cB$.

\begin{lemma}\label{lem:regime}
As long as no move closes a mill, play from $P_0$ has the following properties.
\begin{enumerate}[label=(\alph*),nosep]
\item There is exactly one hole; it is a regular vertex, and it lies in $\cA$ exactly when Blue is to move.
\item Every move slides the stone of an original regular vertex $v$ adjacent to the hole $h$ into $h$; afterwards $h$ is filled and $v$ is the hole.
\item Stones on walls, and stones on vertices that are neither regular nor walls, never move; a stone that has moved never moves again.
\item Every regular vertex runs through the states original, hole, filled in this order (the vertex $h_0$ starts as the hole), and a filled vertex stays filled.
\end{enumerate}
\end{lemma}

\begin{proof}
Induction on the number of moves. No stone is removed, so both players keep more than three stones and the only moves are slides into the hole $h$. Let $h\in\cA$ with Blue to move; the other case is symmetric. The neighbours of $h$ lie in $\cB$ and are regular vertices or walls. Walls in $\cB$ and filled vertices in $\cB$ carry Red, so Blue slides the stone of an original regular vertex $v\in\cB$ into $h$. Afterwards $h$ carries Blue in $\cA$, so it is filled, $v\in\cB$ is the hole, and Red is to move. A stone on a wall, on a filled vertex or on a vertex adjacent to no regular vertex has the colour that is not to move whenever it is next to the hole, or is never next to the hole, so it never moves.
\end{proof}

\begin{lemma}\label{lem:F}
In a position reached from $P_0$ without a mill, every filled regular vertex $v\neq h_0$ has two distinct regular neighbours that are not original: the vertex $n_1$ that received the stone of $v$, which is filled, and the vertex $n_2$ that gave its stone to $v$, which is the hole or filled. If $v\ne h_0$ is the hole, the neighbour that received its stone is filled. Once filled, $h_0$ has the non-original neighbour that gave it its stone.
\end{lemma}

\begin{proof}
The vertex $v$ became the hole by sliding its stone into the hole $n_1$, which was filled by that move and stays filled. Later $v$ was filled by a slide from a neighbour $n_2$ that still carried its original stone, so $n_2\neq n_1$, and $n_2$ became the hole. The vertex $h_0$ never had a stone to give.
\end{proof}

So in this regime every move fills a regular vertex for good; play lasts fewer than $|V|$ moves, no board repeats, and nobody flies. A player to move without a stone next to the hole has no legal move and loses.

\section{The board}\label{sec:board}

Let $(D,s)$ be a normal instance. We build a board $\Brd$; Blue will be the mover. Tiles are described in local coordinates: for a point $O$, a unit vector $\bd$ along an axis and a unit normal $\bn$, the point $\pt{\xi}{\eta}$ is $O+\xi\bd+\eta\bn$. The vectors $\bd,\bn$ are axis-parallel, so collinearity is the same in local and global coordinates. Section~\ref{sec:embed} places everything in the plane.

\paragraph{Vertices of $D$.} Each $v\in V(D)$ gives a regular vertex $c_v$ of class $\cA$ if $v\in V_\cA$ and of class $\cB$ if $v\in V_\cB$. Initially $c_s$ is the hole and Blue is to move; every other $c_v$ carries Red if it is in $\cA$ and Blue if it is in $\cB$.

\paragraph{Wall squares.} For a vertex $v$, a unit vector $\bfv$ and a unit vector $\bev\perp\bfv$, the \emph{decoration} $\Dec(v;\bfv,\bev)$ is the unit square $q_1=v+\bfv$, $q_2=v+2\bfv$, $q_4=v+\bfv+\bev$, $q_3=v+2\bfv+\bev$ with the edges $vq_1$, $q_1q_2$, $q_1q_4$, $q_2q_3$, $q_4q_3$. Its four vertices are walls: their classes alternate starting from the class opposite to that of $v$ ($q_1,q_3$ opposite, $q_2,q_4$ the same), and walls in $\cA$ carry Blue, walls in $\cB$ Red. This is Leucci and Piccirilli's degree gadget \cite[Fig.~10(b)]{lp26} filled with stones. In every decoration the two neighbours $q_2,q_4$ of $q_1$ carry the colour opposite to $q_1$, and the two neighbours $q_1,q_3$ of $q_2$ and of $q_4$ carry the colour opposite to theirs.

\paragraph{Tiles.} Every arc $(u\mv v)$ of $D$ gets one tile, drawn on an axis that leaves $c_u$ in direction $\bd$. If $u\in V_\cB$ (so Red is to move when the token is on $u$) it is an \emph{R-tile}, and if $u\in V_\cA$ a \emph{B-tile}; Figure~\ref{fig:tiles} and Table~\ref{tab:tiles} give both. The edge $ij$ of the R-tile has length $2$; the edges $zj_1$, $j_1i_2$, $jp$ of the B-tile have lengths $3$, $2$, $2$; all other edges of the tiles have length $1$. The designated lines are
\[
D_1=(w,i,j)\ \text{(R-tile)},\qquad D_2=(z,k,p)\ \text{(B-tile)};
\]
both are collinear. In each tile the vertices $x_1,x_2,y_1,y_2$ are \emph{plain}, and the others are its \emph{core}. Names are local to a tile; we write ``the $j$ of the arc $a$'' where needed.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.74]
\begin{scope}
\draw[gray!22,very thin] (-1.4,-4.5) grid (4.9,3.5);
\draw[hl] (2,2)--(2,-1);
\node[lab] at (2.42,-0.02) {$D_1$};
\draw[dashed] (-1,0)--(1,0);
\draw[dashed] (3,0)--(4.8,0) node[lab,above left] {to $c_v$};
\draw (1,0)--(1,1)--(2,1)--(2,2) (2,1)--(2,-1)--(2,-2)--(1,-2) (2,-1)--(3,-1)--(3,0);
\draw (2,2)--(3,2)--(4,2)--(4,3)--(3,3)--(3,2);
\draw (1,-2)--(1,-3)--(1,-4)--(2,-4)--(2,-3)--(1,-3);
\node[ho,label={[lab]below:$c_u$}] at (-1,0) {};
\node[rs,label={[lab]below:$x_1$}] at (1,0) {};
\node[bs,label={[lab]left:$x_2$}] at (1,1) {};
\node[rs,label={[lab]below right:$i$}] at (2,1) {};
\node[rw,label={[lab]left:$w$}] at (2,2) {};
\node[bs,label={[lab]left:$j$}] at (2,-1) {};
\node[rs,label={[lab]right:$g$}] at (2,-2) {};
\node[bs,label={[lab]left:$g'$}] at (1,-2) {};
\node[rs,label={[lab]below:$y_1$}] at (3,-1) {};
\node[bs,label={[lab]above:$y_2$}] at (3,0) {};
\node[bw,label={[lab]below:$q_1$}] at (3,2) {};
\node[rw] at (4,2) {};
\node[rw] at (3,3) {};
\node[bw] at (4,3) {};
\node[bw,label={[lab]left:$q_1$}] at (1,-3) {};
\node[rw] at (1,-4) {};
\node[rw] at (2,-3) {};
\node[bw] at (2,-4) {};
\node[lab] at (1.75,-5.1) {R-tile, $u\in V_\cB$};
\end{scope}
\begin{scope}[shift={(8.2,0)}]
\draw[gray!22,very thin] (-1.4,-4.5) grid (6.9,2.5);
\draw[hl] (2,-1)--(4,-1);
\node[lab] at (3.5,-1.38) {$D_2$};
\draw[dashed] (-1,0)--(1,0);
\draw[dashed] (5,0)--(6.8,0) node[lab,above left] {to $c_v$};
\draw (1,0)--(1,-1)--(2,-1)--(3,-1)--(4,-1) (2,-1)--(2,2)--(4,2)--(4,1)--(4,-1)--(4,-2)--(5,-2) (4,1)--(5,1)--(5,0) (3,-1)--(3,-2);
\draw (3,-2)--(2,-2)--(1,-2)--(1,-3)--(2,-3)--(2,-2);
\draw (5,-2)--(5,-3)--(5,-4)--(6,-4)--(6,-3)--(5,-3);
\node[ho,label={[lab]below:$c_u$}] at (-1,0) {};
\node[bs,label={[lab]above:$x_1$}] at (1,0) {};
\node[rs,label={[lab]left:$x_2$}] at (1,-1) {};
\node[bs,label={[lab]above left:$z$}] at (2,-1) {};
\node[rs,label={[lab]above:$k$}] at (3,-1) {};
\node[bs,label={[lab]right:$p$}] at (4,-1) {};
\node[rs,label={[lab]left:$j_1$}] at (2,2) {};
\node[bs,label={[lab]right:$i_2$}] at (4,2) {};
\node[rs,label={[lab]left:$j$}] at (4,1) {};
\node[bs,label={[lab]right:$y_1$}] at (5,1) {};
\node[rs,label={[lab]above right:$y_2$}] at (5,0) {};
\node[rs,label={[lab]below:$g$}] at (4,-2) {};
\node[bs,label={[lab]right:$g'$}] at (5,-2) {};
\node[bs,label={[lab]below:$k'$}] at (3,-2) {};
\node[bw,label={[lab]above left:$q_1$}] at (2,-2) {};
\node[rw] at (1,-2) {};
\node[rw] at (2,-3) {};
\node[bw] at (1,-3) {};
\node[bw,label={[lab]left:$q_1$}] at (5,-3) {};
\node[rw] at (5,-4) {};
\node[rw] at (6,-3) {};
\node[bw,label={[lab]below right:$\alpha_0$}] at (6,-4) {};
\node[lab] at (2.75,-5.1) {B-tile, $u\in V_\cA$};
\end{scope}
\end{tikzpicture}
\caption{The two arc tiles of an arc $(u\mv v)$, with $\bd$ to the right and $\bn$ up; grid lines are at unit distance. Circles are regular vertices, squares walls; dark red marks Red stones and light blue Blue stones, as initially. The axis continues from $y_2$ towards $c_v$. The highlighted designated lines $D_1=(w,i,j)$ and $D_2=(z,k,p)$ are collinear; the edges $ij$, $zj_1$ and $jp$ cross the axis where it carries no edge. In the tile of the arc $a_0$, the corner $\alpha_0$ of $\Dec(g')$ carries the punisher (Figure~\ref{fig:punisher}).}\label{fig:tiles}
\end{figure}

\begin{table}[t]
\centering\small
\begin{tabular}{>{$}l<{$}>{$}l<{$}>{$}l<{$}l>{\raggedright\arraybackslash}p{5.6cm}}
\toprule
\text{vertex} & \text{position} & \text{class} & stone & neighbours\\
\midrule
\multicolumn{5}{l}{\emph{R-tile} ($c_u\in\cB$); decorations $\Dec(w;\bd,\bn)$ and $\Dec(g';-\bn,\bd)$}\\
x_1 & \pt10 & \cA & Red & $c_u$, $x_2$\\
x_2 & \pt11 & \cB & Blue & $x_1$, $i$\\
i & \pt21 & \cA & Red & $x_2$, $w$, $j$\\
w & \pt22 & \cB & Red (wall) & $i$, $q_1$ of $\Dec(w)$\\
j & \pt2{-1} & \cB & Blue & $i$, $g$, $y_1$\\
g & \pt2{-2} & \cA & Red & $j$, $g'$\\
g' & \pt1{-2} & \cB & Blue & $g$, $q_1$ of $\Dec(g')$\\
y_1 & \pt3{-1} & \cA & Red & $j$, $y_2$\\
y_2 & \pt30 & \cB & Blue & $y_1$, next vertex of the arc path\\
\midrule
\multicolumn{5}{l}{\emph{B-tile} ($c_u\in\cA$); decorations $\Dec(k';-\bd,-\bn)$ and $\Dec(g';-\bn,\bd)$}\\
x_1 & \pt10 & \cB & Blue & $c_u$, $x_2$\\
x_2 & \pt1{-1} & \cA & Red & $x_1$, $z$\\
z & \pt2{-1} & \cB & Blue & $x_2$, $k$, $j_1$\\
k & \pt3{-1} & \cA & Red & $z$, $p$, $k'$\\
p & \pt4{-1} & \cB & Blue & $k$, $j$, $g$\\
j_1 & \pt22 & \cA & Red & $z$, $i_2$\\
i_2 & \pt42 & \cB & Blue & $j_1$, $j$\\
j & \pt41 & \cA & Red & $i_2$, $p$, $y_1$\\
y_1 & \pt51 & \cB & Blue & $j$, $y_2$\\
y_2 & \pt50 & \cA & Red & $y_1$, next vertex of the arc path\\
g & \pt4{-2} & \cA & Red & $p$, $g'$\\
g' & \pt5{-2} & \cB & Blue & $g$, $q_1$ of $\Dec(g')$\\
k' & \pt3{-2} & \cB & Blue & $k$, $q_1$ of $\Dec(k')$\\
\bottomrule
\end{tabular}
\caption{The tiles in local coordinates $\pt\xi\eta=O+\xi\bd+\eta\bn$. All vertices except $w$ are regular.}\label{tab:tiles}
\end{table}

\paragraph{Arc paths.} The \emph{arc path} of $a=(u\mv v)$ is
\[
c_u,\ x_1,\ x_2,\ [\text{core path}],\ y_1,\ y_2,\ f_1,\dots,f_{2m},\ c_v\qquad(m\ge0),
\]
with core path $i,j$ in an R-tile and $z,j_1,i_2,j$ in a B-tile. The $f$'s are further plain vertices: a \emph{bend vertex} at each corner of the polyline along which $a$ is drawn and, if the number of corners is odd, one \emph{straight vertex} $s_a$ on the axis between $y_2$ and the first corner, with a decoration $\Dec(s_a;\bn,\bd)$. Classes alternate along the path and the number of $f$'s is even, so $c_v$ gets the class opposite to that of $c_u$, as it must. All vertices of the arc path other than $c_u,c_v$ are regular and carry their initial stones (Red in $\cA$, Blue in $\cB$). Every plain vertex has exactly two regular neighbours, its neighbours on the path; $s_a$ has in addition the wall $q_1$ of its decoration.

\paragraph{Decorations of the vertices of $D$.} If $c_v$ has degree $1$, or degree $2$ with its two edges opposite, it gets a decoration $\Dec(c_v;\bfv,\bev)$ at a free port $\bfv$ perpendicular to its edges.

\paragraph{The punisher.} This is Leucci and Piccirilli's punisher gadget \cite[\S3.2, Fig.~6, pp.~6--7]{lp26}: a flip-flop part and an impasse part, here joined to the board by a chain of squares in place of their Red buffer of isolated stones. Let $N_0$ be the number of Blue stones defined so far (regular Blue stones and Blue walls), and $Q=N_0+1$; only $Q\ge1$ is used below (Remark~\ref{rem:buffer}). Fix one arc $a_0$ and let $\alpha_0$ be the corner $q_3$ of $\Dec(g')$ in its tile, a Blue wall in $\cA$ with the free ports $-\bn$ and $\bd$. Put $\bd_1=-\bn$ and $\bd_2=\bd$.
\begin{itemize}[nosep]
\item \emph{Buffer.} For $t=1,\dots,Q$: $\beta_t=\alpha_{t-1}+\bd_1$, $\beta'_t=\alpha_{t-1}+\bd_2$, $\alpha_t=\alpha_{t-1}+\bd_1+\bd_2$, with the edges $\alpha_{t-1}\beta_t$, $\alpha_{t-1}\beta'_t$, $\beta_t\alpha_t$, $\beta'_t\alpha_t$. The $\alpha_t$ carry Blue (class $\cA$), the $\beta_t,\beta'_t$ Red (class $\cB$).
\item \emph{Flip-flop.} $F_{0,t}=\alpha_Q+(t+1)\bd_1$ and $F_{1,t}=F_{0,t}+\bd_2$ for $t=0,\dots,3$, joined as a $2\times4$ grid (rows $F_{0,\cdot}$ and $F_{1,\cdot}$, rungs $F_{0,t}F_{1,t}$), plus the edge $\alpha_QF_{0,0}$. All carry Red except $F_{0,3}$, which carries a Blue stone, the \emph{lock}. The Red stone on $F_{1,3}$ is the \emph{shuttle}.
\item \emph{Impasse.} $I_{0,t}=\alpha_Q+(t+1)\bd_2$ and $I_{1,t}=I_{0,t}-\bd_1$ for $t=0,\dots,3$, joined as a $2\times4$ grid, plus the edge $\alpha_QI_{0,0}$. The row $I_{0,\cdot}$ carries Red, the row $I_{1,\cdot}$ Blue.
\end{itemize}
The only neighbours of $F_{0,3}$ are $F_{0,2}$ and $F_{1,3}$, and the only neighbours of $F_{1,3}$ are $F_{1,2}$ and $F_{0,3}$. The rows of the two grids are straight, so their triples are lines under both mill rules. Figure~\ref{fig:punisher} shows the punisher.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.82]
\draw[gray!22,very thin] (-1.5,-6.6) grid (8.5,1.5);
\draw[gray!70] (0,0)--(-1,0)--(-1,1)--(0,1)--(0,0);
\node[rw,opacity=0.45] at (-1,0) {};
\node[bw,opacity=0.45] at (-1,1) {};
\node[rw,opacity=0.45] at (0,1) {};
\draw (0,0)--(0,-1)--(1,-1)--(1,0)--(0,0);
\draw (1,-1)--(1,-2)--(2,-2)--(2,-1)--(1,-1);
\draw (2,-2)--(2,-3) (2,-2)--(3,-2);
\draw (2,-3)--(2,-6) (3,-3)--(3,-6);
\foreach \y in {-3,-4,-5,-6} \draw (2,\y)--(3,\y);
\draw (3,-2)--(6,-2) (3,-1)--(6,-1);
\foreach \x in {3,4,5,6} \draw (\x,-2)--(\x,-1);
\node[bw,label={[lab]above right:$\alpha_0$}] at (0,0) {};
\node[rw,label={[lab]left:$\beta_1$}] at (0,-1) {};
\node[rw,label={[lab]right:$\beta'_1$}] at (1,0) {};
\node[bw,label={[lab]below left:$\alpha_1$}] at (1,-1) {};
\node[rw,label={[lab]left:$\beta_2$}] at (1,-2) {};
\node[rw,label={[lab]above:$\beta'_2$}] at (2,-1) {};
\node[bw,label={[lab]below left:$\alpha_Q$}] at (2,-2) {};
\node[lab,right] at (3.35,-4.5) {flip-flop};
\node[lab] at (0.15,-2.6) {buffer};
\foreach \y in {-3,-4,-5} {\node[rs] at (2,\y) {}; \node[rs] at (3,\y) {};}
\node[bs,label={[lab]left:lock $F_{0,3}$}] at (2,-6) {};
\node[rs,label={[lab]right:shuttle $F_{1,3}$}] at (3,-6) {};
\node[lab,left] at (1.75,-3) {$F_{0,0}$};
\node[lab,right] at (3.25,-3) {$F_{1,0}$};
\foreach \x in {3,4,5,6} {\node[rs] at (\x,-2) {}; \node[bs] at (\x,-1) {};}
\node[lab,right] at (6.25,-2) {$I_{0,\cdot}$ (Red)};
\node[lab,right] at (6.25,-1) {$I_{1,\cdot}$ (Blue)};
\node[lab,above] at (4.5,-0.75) {impasse};
\end{tikzpicture}
\caption{The punisher, drawn with $Q=2$, $\bd_1$ down and $\bd_2$ to the right. It hangs from the Blue wall $\alpha_0$, the corner $q_3$ of $\Dec(g')$ in the tile of $a_0$ (the rest of that decoration is drawn faintly). The chain of squares $\alpha_{t-1}\beta_t\alpha_t\beta'_t$ is the buffer; below $\alpha_Q$ is the flip-flop with the Blue lock on $F_{0,3}$ and the Red shuttle on $F_{1,3}$, and to the right the impasse.}\label{fig:punisher}
\end{figure}

\paragraph{The instance.} The board $\Brd$ consists of all of the above; the configuration has these stones, no stones in hand, the hole on $c_s$, and Blue to move. Blue has $N_0+Q+5$ stones and Red at least $2Q+11$. The regular vertices are the $c_v$ and the vertices of the tiles and arc paths other than $w$; the walls are the vertices $w$ and the decoration vertices, $\alpha_0$ included. The only non-regular vertices adjacent to regular ones are $w$ and the $q_1$ of decorations, and the punisher vertices other than $\alpha_0$ are adjacent only to $\alpha_0$ and to each other. So the initial position satisfies the hypotheses of Section~\ref{sec:regime} with $h_0=c_s\in\cA$, and Lemmas~\ref{lem:regime} and~\ref{lem:F} apply. By Lemma~\ref{lem:regime}(c), no stone of the punisher moves before the first mill.

\section{Which lines can become monochromatic}\label{sec:lines}

From Table~\ref{tab:tiles} and the arc paths, the regular neighbours of the regular vertices are as follows.
\begin{itemize}[nosep]
\item $c_v$: one end vertex of each of its at most three arc paths (an $x_1$ or a last plain vertex); each of these has exactly two regular neighbours and is adjacent to only one vertex $c_\cdot$. In addition $c_v$ may have one wall $q_1$.
\item Plain vertices: exactly two regular neighbours; $s_a$ also has one wall $q_1$.
\item R-core: $i$: $x_2$, $j$ and the wall $w$; $j$: $i$, $g$, $y_1$; $g$: $j$, $g'$; $g'$: $g$ and a wall $q_1$.
\item B-core: $z$: $x_2$, $k$, $j_1$; $k$: $z$, $p$, $k'$; $p$: $k$, $j$, $g$; $j_1$: $z$, $i_2$; $i_2$: $j_1$, $j$; $j$: $i_2$, $p$, $y_1$; $g$: $p$, $g'$; $g'$: $g$ and a wall $q_1$; $k'$: $k$ and a wall $q_1$.
\end{itemize}
So a regular vertex has at most three regular neighbours, and those with three are the $c_v$ of degree $3$ ($v\ne s$; $c_s$ has at most two, since $s$ has out-degree at most $2$ and no entering arc), the $j$ of an R-tile, and the $z$, $k$, $p$, $j$ of a B-tile.

\begin{lemma}\label{lem:lines}
Consider a position of $\Brd$ reached without any mill being closed, and take every path of length two as a line. Lines inside the punisher are not changed by any move.
\begin{enumerate}[label=(\alph*),nosep]
\item The only other lines that can be Red are $D_1=(w,i,j)$ of an R-tile, which requires $i$ original and $j$ filled, and $D_2=(z,k,p)$ of a B-tile, which requires $k$ original and $z,p$ filled.
\item The only other lines that can be Blue are $(k,p,j)$ and $(k,k',q_1)$ of a B-tile, with $q_1$ the wall next to $k'$; both require $k$ filled, and neither is collinear. So under GMG no Blue line arises outside the punisher.
\end{enumerate}
\end{lemma}

\begin{proof}
A line has a middle vertex and two ends of the other class. A Red line consists of original vertices of $\cA$, filled vertices of $\cB$ and Red walls; a Blue line of filled vertices of $\cA$, original vertices of $\cB$ and Blue walls.

\emph{Three regular vertices, middle $v\in\cB$.} Red: $v$ is filled and the ends are original; by Lemma~\ref{lem:F}, $v$ has two non-original regular neighbours besides the two ends, so four regular neighbours, which is impossible ($v\ne c_s$ since $c_s\in\cA$). Blue: $v$ is original and the ends are filled; by Lemma~\ref{lem:F} each end other than $c_s$ has two non-original regular neighbours, neither of them $v$, hence three regular neighbours. The vertices of $\cA$ with three regular neighbours are the $c_v\in\cA$ and the $k$ and $j$ of a B-tile. Among these and $c_s$, two have a common regular neighbour only when they are the $k$ and $j$ of the same B-tile, with common neighbour $p$: an end vertex of an arc path is adjacent to only one $c_\cdot$, and no neighbour of a $k$ or a $j$ is adjacent to a $c_\cdot$. This gives $(k,p,j)$.

\emph{Three regular vertices, middle $v\in\cA$.} Blue: $v$ is filled and the ends are original; by Lemma~\ref{lem:F}, $v$ has four regular neighbours, or $v=c_s$ and has three; impossible. Red: $v$ is original and the ends are filled, each with three regular neighbours: they are among the $c_v\in\cB$, the $j$ of an R-tile and the $z$, $p$ of a B-tile. Two of these have a common regular neighbour only when they are the $z$ and $p$ of the same B-tile (the neighbours $i,g,y_1$ of an R-tile's $j$ are adjacent to no other such vertex). This gives $D_2$.

\emph{Lines with a wall.} The walls adjacent to regular vertices are $w$ and the $q_1$ of decorations. A line with middle $q_1$ contains $q_2$ or $q_4$, whose colour is opposite to that of $q_1$; the line $(i,w,q_1)$ contains the Red wall $w$ and the Blue wall $q_1$; no regular vertex has two wall neighbours. There remain lines with a wall $\omega$ at one end, its regular neighbour $v$ in the middle, and another regular neighbour $u$ of $v$ at the other end.
\begin{itemize}[nosep]
\item $\omega=w$, which is Red, and $v=i$. A Red line needs $i$ original and $u\in\{x_2,j\}$ filled. The vertex $x_2$ has only the regular neighbours $x_1$ and $i$, so if it were filled, $i$ would not be original (Lemma~\ref{lem:F}). So $u=j$, which gives $D_1$.
\item $\omega=q_1$ Red, so $v\in\cA$ is a $c_v$ or an $s_a$. A Red line needs $v$ original and $u$ filled; $u$ is an end vertex of an arc path, or a path neighbour of $s_a$, so it has exactly two regular neighbours, one of them $v$, and by Lemma~\ref{lem:F} $v$ is not original. Impossible.
\item $\omega=q_1$ Blue, so $v\in\cB$ is a $c_v$, an $s_a$, a $g'$ or a $k'$. A Blue line needs $v$ original and $u$ filled. For $c_v$ and $s_a$ this is impossible as before. For $g'$, $u=g$ has two regular neighbours, one of them $g'$; impossible. For $k'$, $u=k$; this is $(k,k',q_1)$.
\end{itemize}
Lines with at most one regular vertex either pass through $w$ or a $q_1$ as above, or lie inside decorations, whose lines contain both colours, or inside the punisher. In $(k,p,j)$ and $(k,k',q_1)$ the vertex $k$ is filled. In local coordinates $k=\pt3{-1}$, $p=\pt4{-1}$, $j=\pt41$, $k'=\pt3{-2}$, $q_1=\pt2{-2}$, so neither triple is collinear.
\end{proof}

\begin{lemma}\label{lem:close}
In the situation of Lemma~\ref{lem:lines}:
\begin{enumerate}[label=(\alph*),nosep]
\item A move closes $D_1$ only if it is Red's slide $g\mv j$, made while $i$ is original, directly after Blue's slide $j\mv y_1$; and Blue can slide $j\mv y_1$ only if $y_1$ is the hole while $j$ is original, that is, only after the stone of $y_1$ went to $y_2$.
\item A move closes $D_2$ only if it is Red's slide $g\mv p$, made while $k$ is original and $z$ is filled, after Blue slid the stone of $p$ to $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $D_1$ is Red only if $j$ is filled and $i$ original. By Lemma~\ref{lem:F} the two non-original neighbours of $j$ are then $g$ and $y_1$: the stone of $j$ went to one of them, and $j$ was refilled from the other. The vertex $g$ is never the hole before $j$ is: its stone can go only to $j$ or to $g'$, and $g'$ becomes the hole only by sliding its stone into $g$. So the stone of $j$ went to $y_1$, and $j$ was refilled by $g\mv j$. The stones on $i$ and $w$ were there before, so this is the move that closes $D_1$; it directly follows $j\mv y_1$, since $j$ is the hole in between. When Blue slid $j\mv y_1$, $y_1$ was the hole and $j$ original, so by Lemma~\ref{lem:F} the stone of $y_1$ had gone to its other neighbour $y_2$.

(b) $D_2$ is Red only if $k$ is original and $z,p$ are filled. The non-original neighbours of $p$ are then $j$ and $g$; as in (a), $g$ is not the hole before $p$ is, so the stone of $p$ went to $j$ and $p$ was refilled by $g\mv p$. If $z$ is filled at that moment, this move closes $D_2$. If $z$ is still original, then after $g\mv p$ the hole is $g$, Blue's only move is $g'\mv g$, and then Red has no legal move (the hole $g'$ is next to $g$, now Blue, and to the Blue wall $q_1$); so $z$ is never filled later. No other move completes $D_2$, since $k$ must stay original.
\end{proof}

\section{Play along an arc}\label{sec:arcs}

\begin{definition}\label{def:canonical}
For a history $\pi=(v_0=s,\dots,v_t)$, the \emph{canonical position} $\Pi(\pi)$ of $\Brd$ has the hole on $c_{v_t}$; for $r<t$ the vertex $c_{v_r}$ and the inner vertices of the arc path of $(v_r\mv v_{r+1})$ are filled; every other vertex is as initially.
\end{definition}

$\Pi((s))$ is the initial position. In $\Pi(\pi)$ Blue is to move exactly when $x(\pi)\in V_\cA$ (Lemma~\ref{lem:regime}(a)), which is when the mover is to move in GG, and no mill has been closed. Let $x=x(\pi)$ and let $P$ be the player to move. The stones of $P$ next to the hole $c_x$ are those on the $x_1$ of each arc leaving $x$ and on the last plain vertex of each arc entering $x$ other than the last arc of $\pi$. Indeed, $x$ has been visited once, so no arc leaving $x$ has been traversed; the last plain vertex of the last arc of $\pi$ is filled and carries the opponent's colour; a decoration wall next to $c_x$ carries the opponent's colour (Red next to $\cA$, Blue next to $\cB$); and arcs not on $\pi$ are untouched. The forward slide of $x_1$ is analysed in Lemmas~\ref{lem:fwdR} and~\ref{lem:fwdB}, the slide of a last plain vertex (a \emph{reversal}) in Lemma~\ref{lem:rev}. ``Forced'' means that the player has no other legal move.

\begin{lemma}[forward, R-tile]\label{lem:fwdR}
Let $x\in V_\cB$ (Red to move in $\Pi(\pi)$) and $a=(x\mv y)$. After Red's slide $x_1\mv c_x$:
\begin{enumerate}[nosep]
\item hole $x_1$: Blue $x_2\mv x_1$, forced (the other neighbour $c_x$ is now Red);
\item hole $x_2$: Red $i\mv x_2$, forced;
\item hole $i$: Blue $j\mv i$, forced ($x_2$ is Red, $w$ is a Red wall);
\item hole $j$: Red has $y_1\mv j$ and $g\mv j$ ($i$ is Blue). After $g\mv j$ no mill closes ($D_1$ needs $i$ original); the hole is $g$, Blue plays $g'\mv g$, and the hole $g'$ has only Blue neighbours ($g$ and the wall $q_1$), so Red has no legal move and loses;
\item after $y_1\mv j$, hole $y_1$: Blue $y_2\mv y_1$, forced;
\item while the hole is a plain vertex other than the last one ($y_2,f_1,\dots,f_{2m-1}$): the slide of the next vertex of the arc path is forced (a plain vertex has only its two path neighbours and, for $s_a$, a wall of the colour not to move);
\item hole at the last plain vertex ($f_{2m}$, or $y_2$ if $m=0$), Red to move: its neighbours are the previous path vertex (Blue) and $c_y$. If $y\notin S(\pi)$, then $c_y$ is original (Red), the slide $c_y\mv$ hole is forced, and the position is $\Pi(\pi\cdot y)$ with Blue to move. If $y\in S(\pi)$, then $c_y$ is filled (Blue) and Red has no legal move.
\end{enumerate}
No move in steps 1--7 closes a mill.
\end{lemma}

\begin{lemma}[forward, B-tile]\label{lem:fwdB}
Let $x\in V_\cA$ (Blue to move in $\Pi(\pi)$) and $a=(x\mv y)$. After Blue's slide $x_1\mv c_x$:
\begin{enumerate}[nosep]
\item hole $x_1$: Red $x_2\mv x_1$, forced;
\item hole $x_2$: Blue $z\mv x_2$, forced;
\item hole $z$: Red has $j_1\mv z$ and $k\mv z$ ($x_2$ is Blue). After $k\mv z$ the hole is $k$ and Blue plays $k'\mv k$, which closes no mill: of the lines of Lemma~\ref{lem:lines}(b), $(k,k',q_1)$ has $k'$ empty and $(k,p,j)$ has $j$ original (Red). The hole $k'$ has only Blue neighbours ($k$ and the wall $q_1$), so Red has no legal move and loses;
\item after $j_1\mv z$, hole $j_1$: Blue $i_2\mv j_1$, forced;
\item hole $i_2$: Red $j\mv i_2$, forced;
\item hole $j$: Blue has $y_1\mv j$ and $p\mv j$ ($i_2$ is Red). After $p\mv j$ the hole is $p$, and Red plays $g\mv p$, which closes $D_2$ ($z$ is filled by step 3, $k$ is original); Red then wins by Proposition~\ref{prop:punisher}. So $p\mv j$ loses for Blue;
\item after $y_1\mv j$, hole $y_1$: Red $y_2\mv y_1$, forced;
\item while the hole is a plain vertex other than the last one: forced slides along the path;
\item hole at the last plain vertex, Blue to move: if $y\notin S(\pi)$, the slide $c_y\mv$ hole is forced and the position is $\Pi(\pi\cdot y)$ with Red to move; if $y\in S(\pi)$, then $c_y$ is filled (Red) and Blue has no legal move.
\end{enumerate}
Apart from $g\mv p$ in step 6, no move in steps 1--9 closes a mill.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:fwdR} and~\ref{lem:fwdB}]
The legal moves at each hole are read off the neighbour lists of Section~\ref{sec:lines} and the states of the vertices: the vertex that received the hole's stone carries the opponent's colour, walls next to regular vertices carry the colour that cannot move there (Lemma~\ref{lem:regime}), and the remaining neighbours are original. By Lemmas~\ref{lem:lines} and~\ref{lem:close}, a Red move closes a mill only as $g\mv j$ with $i$ original, which is not the case in step 4 of Lemma~\ref{lem:fwdR}, where $i$ is filled, or as $g\mv p$ after $p\mv j$ with $z$ filled and $k$ original, which is step 6 of Lemma~\ref{lem:fwdB}. Blue moves close no mill under GMG (Lemma~\ref{lem:lines}(b)); under GMG-NC a Blue line needs a filled $k$, and every $k$ is original throughout, except in step 3 of Lemma~\ref{lem:fwdB}, which is treated there.
\end{proof}

\paragraph{Timing.} From the first slide out of $c_x$ to the arrival in $\Pi(\pi\cdot y)$, an R-tile arc takes $7+2m$ moves and a B-tile arc $9+2m$. Both numbers are odd, so in $\Pi(\pi\cdot y)$ the opponent of the player who left $x$ is to move, as in GG. The tile cores $g,g'$ (and $k,p,k'$) are not on the arc path and stay original in canonical positions.

\begin{lemma}[reversal]\label{lem:rev}
In $\Pi(\pi)$, let $P$ slide the last plain vertex $e$ of an arc $a=(u\mv x)$ that is not on $\pi$ into $c_x$. Then $P$ loses: the opponent has a strategy that wins against every continuation.
\end{lemma}

\begin{proof}
All vertices of the arc path of $a$ are original.

\emph{$P=$ Blue}, so $x\in V_\cA$, $a$ has an R-tile and $e\in\cB$. The hole is $e$ and Red is to move. Going backwards along $f_{2m},\dots,f_1,y_2,y_1$, every slide of the preceding path vertex into the hole is the only legal move of the player to move: the path vertex behind the hole, towards $c_x$, carries the opponent's stone, and a wall next to $s_a$ has the opponent's colour. In particular, at the hole $y_1$ Blue must slide $j\mv y_1$. Now the hole is $j$, Red is to move, and Red slides $g\mv j$: $i$ is original and $w$ is a Red wall, so $D_1$ closes, and Red wins by Proposition~\ref{prop:punisher}. No earlier move of this run closes a mill (Lemmas~\ref{lem:lines} and~\ref{lem:close}).

\emph{$P=$ Red}, so $x\in V_\cB$, $a$ has a B-tile and $e\in\cA$. The hole is $e$ and Blue is to move. The backward run along $f_{2m},\dots,f_1,y_2,y_1$ is forced for both players as before, and at the hole $y_1$ Red must slide $j\mv y_1$. Now the hole is $j$, Blue is to move, and Blue plays $p\mv j$ (the neighbours $i_2$ and $p$ of $j$ are original, $y_1$ is Red). The hole is $p$; its neighbours are $j$ (Blue) and $k$, $g$ (Red, original).
\begin{itemize}[nosep]
\item Red $g\mv p$ closes no mill, because $z$ is original (Lemma~\ref{lem:close}(b)). The hole is $g$, Blue plays $g'\mv g$, and Red has no legal move (the hole $g'$ is between $g$, now Blue, and a Blue wall).
\item Red $k\mv p$ closes no mill ($D_2$ needs $k$ original). The hole is $k$, Blue plays $k'\mv k$, and Red has no legal move (the hole $k'$ is between $k$, now Blue, and a Blue wall). This Blue move closes no mill: $(k,k',q_1)$ has $k'$ empty and $(k,p,j)$ has $p$ Red.
\end{itemize}
Blue's moves in this run close no mill: under GMG by Lemma~\ref{lem:lines}(b), and under GMG-NC because a Blue line needs a filled $k$, which happens only at the last move, treated above. So Red loses.
\end{proof}

\section{The punisher}\label{sec:punisher}

Proposition~\ref{prop:punisher} is used at two kinds of positions, which are the only positions at which Red closes a mill under the strategies of Section~\ref{sec:proof}. A \emph{position of type $T$} is one reached from some canonical position $\Pi(\pi)$ either by the forward play of Lemma~\ref{lem:fwdB} up to Red's $g\mv p$ in step~6, which closes $D_2$, or by Blue's reversal and the forced run of Lemma~\ref{lem:rev} up to Red's $g\mv j$, which closes $D_1$, and then by Red's removal of the lock. We call the tile in which the mill was closed the \emph{mill tile}.

\begin{lemma}\label{lem:Tlines}
In a position of type $T$ every line contains a Red stone, except the two triples of the row $I_{1,\cdot}$ and, under GMG-NC only, the triple $(g,g',q_1)$ of the mill tile, with $q_1$ the wall next to $g'$.
\end{lemma}

\begin{proof}
Let $x=x(\pi)$. In $T$ the vertices $c_v$ with $v\in S(\pi)$, and the inner vertices of the arc paths of $\pi$ are filled. In the arc in progress, the filled vertices are $x_1,x_2,z,j_1,i_2,j,p$ in the B-tile case (the arc leaves $x$), and the arc path from its last plain vertex back to $j$ in the R-tile case (the arc enters $x$); its far end $c_v$ is filled exactly if $v\in S(\pi)$. The $g$ of the mill tile is empty, the lock is gone, and every other regular vertex is original. In particular every $k$ is original, and every $g$ other than that of the mill tile is original, since a $g$ moves only into its $j$ or $p$. So, outside the punisher, a vertex of $\cA$ carries Red if it is an original regular vertex, carries Blue if it is filled or a wall, and is empty if it is the $g$ of the mill tile; a vertex of $\cB$ carries Blue exactly if it is an original regular vertex. We consider the middle vertex of a line; lines whose middle vertex carries Red contain a Red stone.

\emph{Middle in $\cA$.} By Lemma~\ref{lem:F}, applied before the mill, a filled regular vertex has two non-original regular neighbours and at most three regular neighbours, so at most one original neighbour; $c_s$ has at most two regular neighbours, one of them not original. Every Blue wall has a Red stone among any two of its neighbours: $q_1$ of a decoration on a vertex of $\cB$ has the Red walls $q_2,q_4$; $q_3$ has $q_2,q_4$, and $\alpha_0$ also $\beta_1,\beta'_1$; $q_2$ and $q_4$ of a decoration on a vertex of $\cA$ have only $q_1,q_3$, both Red; $\alpha_t$ ($t\ge1$) has only the Red $\beta$'s, $F_{0,0}$ and $I_{0,0}$. The empty $g$ of the mill tile has the neighbours $g'$ and the Red stone that closed the mill.

\emph{Middle $b\in\cB$, original.} We show that at most one neighbour of $b$ is not Red, except for $b=g'$ in the mill tile. By Lemma~\ref{lem:F}, a filled vertex of $\cA$ with only two regular neighbours (a plain vertex, $i$, $j_1$, $g$) has no original regular neighbour; so a filled neighbour in $\cA$ of the original vertex $b$ is a $c_v$ (possibly $c_s$) or the $j$ of a B-tile.
\begin{itemize}[nosep]
\item $b=c_v\in\cB$ with $v\notin S(\pi)$: its regular neighbours are end vertices of arcs at $v$. Such an arc is untraversed, or it is the arc in progress, whose filling has not reached the end vertex next to $c_v$ (if $v$ is its head, the filling stopped at $j$ or $p$; if $v$ is its tail, the filling came from the head and stopped at $j$). So these neighbours are original and Red, and only the wall $q_1$ may be non-Red.
\item $b$ plain: its two path neighbours are in $\cA$; one of them is non-Red only if it is a $c_v$ ($b$ an end vertex) or the $j$ of a B-tile ($b=y_1$), and then the other one is plain ($x_2$, $y_2$ or the preceding plain vertex), hence Red. For $b=s_a$ both path neighbours are plain, hence Red, and only the wall $q_1$ remains.
\item R-core: for $b=j$, the neighbours $i$ and $g$ are Red; for $b=g'$, the neighbours are $g$ and a wall $q_1$, and $g$ is Red except in the mill tile, where it is empty.
\item B-core: for $b=z$, $x_2$ and $k$ are Red; for $b=i_2$, $j_1$ is Red; for $b=p$, $k$ and $g$ are Red; for $b=k'$, $k$ is Red; $b=g'$ is as in the R-core.
\end{itemize}

\emph{Punisher.} A line inside the flip-flop contains a Red stone, since the only non-Red vertex there is the empty $F_{0,3}$. A line inside the impasse contains a vertex of the Red row unless it is a triple of $I_{1,\cdot}$. Lines of the buffer contain a $\beta$, and lines through $\alpha_Q$ contain a $\beta$, $F_{0,0}$ or $I_{0,0}$.

So the lines without a Red stone are those claimed. The triple $(g,g',q_1)$ is not collinear: it is $\pt2{-2},\pt1{-2},\pt1{-3}$ in an R-tile and $\pt4{-2},\pt5{-2},\pt5{-3}$ in a B-tile.
\end{proof}

\begin{proposition}\label{prop:punisher}
Let Red close $D_1$ or $D_2$ as in the definition of type $T$. Then Red can force a win, under GMG and under GMG-NC, whether removal is compulsory or optional, and whether a Blue stone that lies on a Blue line may be removed when all Blue stones do (as in GMG) or never. Red's strategy never moves a Red stone other than the shuttle, and the game ends within $2(N_0+Q)+2$ further moves.
\end{proposition}

\begin{proof}
Red removes the lock on $F_{0,3}$: every line through $F_{0,3}$ contains $F_{0,2}$ or $F_{1,3}$, which are Red, so the lock lies on no Blue line and may be removed under either clause. The position is now of type $T$. From then on Red moves only the shuttle, $F_{1,3}\mv F_{0,3}$, then $F_{0,3}\mv F_{1,3}$, and so on. Each of these moves closes a mill, the straight row $(F_{0,1},F_{0,2},F_{0,3})$ or $(F_{1,1},F_{1,2},F_{1,3})$, and after each of them Red removes a Blue stone outside the row $I_{1,\cdot}$, as long as one exists. We show by induction on the moves that the following hold at every Blue turn.
\begin{enumerate}[label=(\roman*),nosep]
\item Blue has never closed a mill, so no Red stone has been removed, and no Red stone other than the shuttle has moved.
\item The four stones of $I_{1,\cdot}$ are in place, so Blue has at least four stones and never flies.
\item Every line that is not a triple of $I_{1,\cdot}$ and not, under GMG-NC, $(g,g',q_1)$ of the mill tile contains a Red stone that never moves, and the set $\{g,g',q_1\}$ of the mill tile holds at most two Blue stones.
\end{enumerate}
At $T$, (i) and (ii) hold, and (iii) holds by Lemma~\ref{lem:Tlines}, because every line through $F_{0,3}$ or $F_{1,3}$ contains $F_{0,2}$ or $F_{1,2}$, and $\{g,g',q_1\}$ holds the Blue stones of $g'$ and $q_1$ and the empty $g$. Assume them at a Blue turn. The stones of $I_{1,\cdot}$ never move, since their neighbours are each other and the fixed Red row $I_{0,\cdot}$; a mill is closed only by a move onto one of its vertices, so Blue cannot close a triple of $I_{1,\cdot}$. The vertices outside $\{g,g',q_1\}$ adjacent to it are the Red stone that closed the mill (on $j$ or $p$) and the Red walls $q_2,q_4$ of $\Dec(g')$, which never move; as Blue only slides, no Blue stone enters the set, so it never holds three Blue stones. Every other line keeps a fixed Red stone. Hence Blue's move closes no mill, and (i)--(iii) persist through Blue's move and through Red's shuttle move and removal, which removes a stone outside $I_{1,\cdot}$.

By (iii), the Blue lines are exactly the triples of $I_{1,\cdot}$, so every Blue stone outside $I_{1,\cdot}$ lies on no Blue line and may be removed under either clause. The vertices $F_{0,3}$ and $F_{1,3}$ have no neighbours besides $F_{0,2}$, $F_{1,2}$ and each other, and Blue never flies, so the shuttle always has its move; Red keeps all its stones, so Red never lacks a legal move and never falls below three stones. After the lock, Blue has $N_0+Q$ stones outside $I_{1,\cdot}$. After at most that many shuttle moves Blue has exactly the four stones of $I_{1,\cdot}$, is to move, and has no legal move, since all their neighbours are occupied and four stones do not fly: Red has won. If Blue has no legal move earlier, Red has won earlier. Red's removals are the ones it chooses, so optional removal changes nothing.
\end{proof}

\begin{remark}\label{rem:buffer}
The proof uses only $Q\ge1$: the buffer connects the punisher to the board. With $Q=N_0+1$, Red also wins after any first Red mill in the single-hole regime by the counting argument of Leucci and Piccirilli \cite[p.~7]{lp26}, under the removal clause of GMG: the $2Q$ buffer stones $\beta$ lie on no Red line and absorb every removal Blue might make before Blue runs out of stones outside the impasse, so the flip-flop and the row $I_{0,\cdot}$ stay intact. We do not need this.
\end{remark}

\section{Correctness}\label{sec:proof}

\begin{proposition}\label{prop:main}
For every history $\pi$, the player who wins GG from $\pi$ can force a win in $\Brd$ from $\Pi(\pi)$, under GMG and under GMG-NC.
\end{proposition}

\begin{proof}
Induction on the number $|V(D)\setminus S(\pi)|$ of unmarked vertices. Let $P$ be the player to move in $\Pi(\pi)$, $O$ the opponent, and $x=x(\pi)$. By Section~\ref{sec:arcs}, $P$'s legal moves are the forward slides of $x_1$ of the arcs leaving $x$ and the reversals.

\emph{Case 1: $P$ wins GG from $\pi$}, by moving to some $y\notin S(\pi)$ such that $O$ loses GG from $\pi\cdot y$. Then $P$ slides $x_1$ of $(x\mv y)$. If $P$ is Red, the arc has an R-tile (Lemma~\ref{lem:fwdR}): Blue's moves are all forced, and Red plays $y_1\mv j$ in step~4. If $P$ is Blue, the arc has a B-tile (Lemma~\ref{lem:fwdB}): Red's moves are forced except for the alternative $k\mv z$ in step~3, after which Red loses, and Blue plays $y_1\mv j$ in step~6. So either $O$ has lost, or the play reaches $\Pi(\pi\cdot y)$ with $O$ to move. Since $P$ wins GG from $\pi\cdot y$, by induction $P$ can force a win from $\Pi(\pi\cdot y)$.

\emph{Case 2: $P$ loses GG from $\pi$.} Then for every arc $(x\mv y)$, either $y\in S(\pi)$, or $y\notin S(\pi)$ and $O$ wins GG from $\pi\cdot y$. Whatever $P$ plays, $O$ wins.
\begin{itemize}[nosep]
\item $P$ slides $x_1$ of $(x\mv y)$. $O$ answers by the moves of Lemma~\ref{lem:fwdR} or~\ref{lem:fwdB}, which are forced for $O$ except that Red plays $j_1\mv z$ in step 3 of Lemma~\ref{lem:fwdB}. If $P$ deviates (Red: $g\mv j$ in step~4 of Lemma~\ref{lem:fwdR}; Blue: $p\mv j$ in step~6 of Lemma~\ref{lem:fwdB}), $P$ loses as shown there, in the second case through Red's mill $D_2$ and Proposition~\ref{prop:punisher}. If $y\in S(\pi)$, $P$ ends without a legal move. Otherwise the play reaches $\Pi(\pi\cdot y)$ with $O$ to move, and $O$ wins by induction.
\item $P$ reverses: $P$ loses by Lemma~\ref{lem:rev}.
\end{itemize}
In particular, if $P$ has no legal move at all in $\Pi(\pi)$, $P$ has lost, in agreement with GG.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given an instance of the Corollary of Section~\ref{sec:gg}, apply Lemma~\ref{lem:normal}. If it returns the winner, output a fixed instance of $\Brd$ with that answer; otherwise output $\Brd$ for the normal instance, with the embedding of Lemma~\ref{lem:embed}, Blue to move and no stones in hand. By Proposition~\ref{prop:main} for $\pi=(s)$: if the mover wins GG, Blue can force a win; if the mover loses GG, Red can force a win, and then Blue cannot. So
\[
\text{Blue (the next player to move) can force a win}\iff\text{the mover wins GG on }(D,s),
\]
\[
\text{Red (the second player to move) can force a win}\iff\text{the mover loses GG on }(D,s).
\]
By Section~\ref{sec:gg} both GG questions are $\PSPACE$-hard, and by Lemma~\ref{lem:embed} the reduction runs in polynomial time. The instances have the stated form: no stones in hand, one empty vertex, and the properties of Lemma~\ref{lem:embed}. Lemmas~\ref{lem:lines}--\ref{lem:rev} and Propositions~\ref{prop:punisher} and~\ref{prop:main} hold under GMG and under GMG-NC, and Lemma~\ref{lem:embed} does not depend on the mill rule, so the same instances and equivalences prove the statement for GMG-NC. GMG-NC instances are GMG-G instances, and both GMG and GMG-G are special cases of GMG-L.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:robust}]
By Proposition~\ref{prop:main} for $\pi=(s)$, exactly one player can force a win. The winning strategies of its proof consist of slides in the single-hole regime and, when Red closes $D_1$ or $D_2$, the strategy of Proposition~\ref{prop:punisher}. The winner wins by leaving the opponent without a legal move. The single-hole phase has fewer than $|V|$ moves (Lemma~\ref{lem:regime}), and the punisher phase at most $2(N_0+Q)+2<2|V|$.

\emph{Mills along the winner's plays.} Blue never closes a mill. Before Red's first mill this holds under GMG by Lemma~\ref{lem:lines}(b); under GMG-NC a Blue line needs a filled $k$, that is, a Red move of the stone on a $k$, which Red's winning strategy never makes, and which Blue's winning strategy answers by $k'\mv k$, closing no mill and blocking Red (Lemmas~\ref{lem:fwdB} and~\ref{lem:rev}). After Red's first mill it holds by Proposition~\ref{prop:punisher}. Red closes a mill only when Red is the winner: by Lemma~\ref{lem:close}, $D_1$ closes only after Blue's slide $j\mv y_1$ with the hole coming from $y_2$, which happens only in a Blue reversal, and $D_2$ only after Blue's $p\mv j$, and Blue's winning strategy plays neither. So the only mills along the winner's plays are Red's, at positions of type $T$ and in the punisher phase.

\emph{No flight, no repetition.} Until the first mill no stone is removed and both players keep more than three stones; afterwards Red keeps all its stones and Blue at least four. No board repeats along a play that follows the winner's strategy: in the single-hole phase every move fills a regular vertex for good (Lemma~\ref{lem:regime}); Red's first mill removes a Blue stone for good; in the punisher phase every Red move removes a Blue stone, so two boards separated by a Red move differ in the number of Blue stones, and two consecutive boards differ by Blue's slide. Configurations then do not repeat either.

(a) On these instances a player can avoid losing exactly when that player can force a win, so \Prob{GMG-NotLose} has the same answers as \Prob{GMG-Win}, and Theorem~\ref{thm:main} gives its hardness. (b) A draw rule keyed on repeated configurations or boards never fires along the winner's plays, so the winner still wins, and the loser cannot force a win or avoid losing. (c) The only removals along the winner's plays are Red's in Proposition~\ref{prop:punisher}, which are legal and wanted under all the readings listed; so optional removal and the rule that a stone in a mill can never be removed change neither strategy. The remaining readings of Section~\ref{sec:readings} are not reached: no stones are in hand and nobody places a stone, no player falls to three stones, and when a mill is closed the opponent has stones on the board.
\end{proof}

\section{The embedding}\label{sec:embed}

\begin{lemma}\label{lem:embed}
The board $\Brd$ can be computed in time polynomial in the size of $D$, together with a planar rectilinear embedding with integer coordinates, in which every vertex has degree $2$, $3$ or $4$ and the two edges at every vertex of degree $2$ are orthogonal. The lines $D_1$, $D_2$ and the rows of the flip-flop and the impasse are collinear, as in the local coordinates. The graph is connected and bipartite.
\end{lemma}

\begin{proof}
\emph{The drawing of $D$.} The underlying multigraph of $D$ is planar with maximum degree $3$; two antiparallel arcs form a double edge, and we subdivide one of them once to obtain a simple graph $H$. It is connected, since every vertex of $D$ is reachable from $s$. A planar embedding of $H$ can be computed in linear time \cite{ht74,mm96} (see \cite[\S\S1.4, 1.6]{pat13}). By the theorem of Tamassia and Tollis \cite{tt89} as stated in \cite[Thm.~7.3]{dg13}, every connected $4$-plane graph with $n$ vertices has an orthogonal grid drawing in $O(n^2)$ area in which no edge has more than four bends: the drawing realizes the given planar embedding, vertices and bends lie on integer points, and every edge is an alternating sequence of horizontal and vertical segments \cite[\S\S7.2.1, 7.3.1]{dg13}. The construction of \cite[\S7.3.1]{dg13} starts from a visibility representation, which is computed in linear time \cite[Thm.~7.2]{dg13}, and constructions of this kind yield orthogonal drawings in linear time \cite[\S7.1]{dg13}, as the title of \cite{tt89} states. We use only that a planar orthogonal grid drawing of polynomial size can be computed in polynomial time; no bound on the number of bends per edge is needed, since the bend vertices and $s_a$ handle any number of corners. Let $\Gamma$ be such a drawing of $H$, in which each arc of $D$ is drawn as the polyline of its edge, or of its two edges through the subdivision point, and scale it by
\[
L:=4\lceil(2Q+40)/4\rceil .
\]
The number $N_0$, hence $Q$, does not depend on $L$, since the arc paths have one vertex per corner and not per unit of length; so $L$ and all coordinates are polynomial in the size of $D$.

\emph{Placing the tiles.} Draw $c_v$ at the image of $v$. For an arc $a$ whose polyline leaves $c_u$ in direction $\bd$, put the origin $O$ of its tile on the first segment at distance $L/4$ from $c_u$; the first segment has length at least $L$. The tile then lies within distance $6$ of $O$ along the axis and within distance $4$ of the axis. Join $c_u$ to $x_1$, and $y_2$ to the next vertex of the arc path, by straight edges along the polyline. Put a bend vertex on every corner of the polyline, and $s_a$, if needed, at distance $L/2$ from $c_u$ on the first segment, with its decoration on the side $\bn$. Everything drawn for $a$ lies within distance $4$ of its polyline. Near a vertex of $D$, the tiles of different arcs occupy the boxes at distance between $L/4$ and $L/4+6$ along different directions, so they are disjoint, and decorations of vertices of $D$ lie within distance $2$ of them. Two facts of planar orthogonal grid drawings separate the polylines. (i) Features that are not incident lie at least one grid unit apart: two disjoint axis-parallel segments with integer endpoints have disjoint projections on one of the axes, with a gap of at least $1$, and the same holds for a grid point off a segment. (ii) The edges at a vertex leave it in distinct directions, since two edges leaving in the same direction would overlap. After scaling, by (i) different polylines are at distance at least $L$ from each other away from common endpoints, and by (ii) the tiles at a common endpoint lie along different directions. So nothing overlaps. Which other triples happen to be collinear does not matter, since Lemma~\ref{lem:lines} treats every path of length two; what is used is that $D_1$, $D_2$ and the rows of the two grids are straight, which holds by the coordinates.

\emph{Placing the punisher.} The punisher hangs from $\Dec(g')$ of the tile of $a_0$ into the grid cell of $\Gamma$ on the side $-\bn$ of the first unit of the first segment of $a_0$. The interior of that cell is free of $\Gamma$, and what our construction puts into it, except the punisher, lies within distance $4$ of its boundary. In the local coordinates of the tile of $a_0$, the punisher occupies points $\pt\xi\eta$ with $\xi\le Q+10$ and $-(Q+8)\le\eta\le-4$. Since $3L/4\ge Q+16$, it stays at distance at least $5$ from the three other sides of the cell. It meets the tile of $a_0$ only in $\alpha_0$: the points of that tile with $\eta\le-3$ belong to $\Dec(g')$ and, in a B-tile, to $\Dec(k')$, at $\xi\in\{1,2\}$, while the punisher has $\xi\ge6$ in a B-tile and $\xi\ge2$ in an R-tile, whose only points with $\eta\le-3$ are those of $\Dec(g')$. It also avoids $s_{a_0}$, which is decorated on the other side.

\emph{Degrees.} Plain vertices other than $s_a$ have degree $2$, and their edges are orthogonal: $x_1,x_2,y_1,y_2$ by the coordinates, bend vertices by construction. The vertex $s_a$ has degree $3$. The core vertices have the degrees of Table~\ref{tab:tiles}: $g$, $j_1$, $i_2$ have degree $2$ with orthogonal edges, and $w$, $g'$, $k'$ have degree $2$ with orthogonal edges thanks to their decorations. A vertex $c_v$ has degree between $2$ and $3$ after its decoration, with orthogonal edges if it has degree $2$. Decoration vertices have degree $2$ or $3$, and $\alpha_0$ has degree $4$. In the buffer every $\alpha_t$ has degree $4$ ($\alpha_Q$: $\beta_Q$, $\beta'_Q$, $F_{0,0}$, $I_{0,0}$) and every $\beta$ has degree $2$ with orthogonal edges. In the grids, $F_{0,0}$ and $I_{0,0}$ have degree $3$ (they are joined to $\alpha_Q$), the other corners degree $2$ with orthogonal edges, and the remaining vertices degree $3$.

\emph{Connected and bipartite.} $D$ is connected, every tile and decoration hangs on an arc path or a $c_v$, and the punisher hangs on $\alpha_0$. The classes given in Section~\ref{sec:board} form a bipartition: arc paths alternate and have an even number of inner $f$'s, decorations alternate, and the buffer and the grids are bipartite with the classes induced from $\alpha_0\in\cA$.
\end{proof}

\section{What EXPTIME-hardness would need}\label{sec:exptime}

On the instances of Theorem~\ref{thm:main} the winner is the winner of a generalized geography game (Proposition~\ref{prop:main}), so \Prob{GMG-Win} restricted to them is in $\PSPACE$ and cannot be $\EXPTIME$-hard unless $\EXPTIME=\PSPACE$. The reason is a general property of single-hole positions on bipartite boards.

\begin{proposition}\label{prop:short}
Let $G$ be bipartite, and let a configuration have no stones in hand, more than three stones of each colour and exactly one empty vertex. Then along every play, until the first move that closes a mill, every stone moves at most once. In particular, a mill is closed or the game ends within fewer than $|V|$ moves.
\end{proposition}

\begin{proof}
Until the first mill no stone is removed, so every move is a slide into the unique empty vertex, which then moves to the vacated vertex, on the other side of the bipartition. Suppose a player moves a stone from $v$ to $h$ at move $t$. After move $t$ the empty vertex is $v$, and before a later move $t'$ it has moved $t'-t-1$ times, so it lies on the side of $h$ exactly when $t'-t$ is even, which is when the same player is to move. But that player can move the stone on $h$ only into an empty neighbour of $h$, which lies on the other side. So the stone never moves again. Each move moves a stone for the first time, and there are fewer than $|V|$ stones.
\end{proof}

So on bipartite boards with one empty vertex, the play before the first mill is a game tree of polynomial depth: on any family of such instances in which the winner from the positions right after a first mill can be decided in polynomial space, \Prob{GMG-Win} is decidable in polynomial space. Hardness for $\EXPTIME$ therefore has to come from positions outside the hypotheses of Proposition~\ref{prop:short}: positions with several empty vertices (such as the positions after a removal), with stones in hand, or with a player who has three stones, or boards that are not bipartite, which the restrictions of Theorem~\ref{thm:main} exclude. We list what a reduction of that kind must achieve, without claiming that it can.
\begin{itemize}[nosep]
\item \emph{Reusable state.} Stones must be able to return to vertices they left. With two or more empty vertices the parity argument above is gone: every stone next to an empty vertex may move, and since there is no pass, every such free move must be shown harmless, or punished.
\item \emph{A source game with local, planar and reversible moves.} Candidates are unbounded two-player constraint logic, which is $\EXPTIME$-complete even for planar graphs \cite[Thm.~23]{hea06}, the formula games of Stockmeyer and Chandra \cite{sc79}, and token positional games with token sliding, which are $\EXPTIME$-complete even on hypergraphs of rank $2$ with a single Maker token \cite[Thm.~22]{bdg26}. An asymmetric plan fits \Prob{GMG-Win}: Red tries to close one mill, after which a punisher as in Section~\ref{sec:punisher} wins, and Blue only prevents it, possibly forever; infinite play is not a win for Red.
\item \emph{Obstacles.} In Morris, blocking is only occupancy of the target vertex, so a move that requires two conditions needs a corridor of two steps; both players can close mills on any line that becomes monochromatic by accident; and the removal after a mill is a free choice among all removable stones of the opponent.
\end{itemize}
None of these has been worked out. Whether GMG is in $\PSPACE$ is open as well.

\paragraph{Acknowledgment and AI assistance.}
Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, and searched for precedents.

\appendix

\section{Computer checks}\label{app:checks}

The proofs above do not depend on computation. All runs were single processes of a few seconds; they used an implementation of the rules of Section~\ref{sec:gmg} with both mill rules, the removal clause of GMG, slides, flights and removals.

\emph{Abstract boards.} For $1400$ random bipartite digraphs of maximum degree at most $3$, boards with the port structure of the tiles (without decorations) were built, and the single-hole game was searched exhaustively over every position reachable without a mill, with a Red mill counted as a Red win; the winner agreed with the winner of geography in every instance, under both mill rules. Red mills occurred only on $D_1$ and $D_2$; Blue mills occurred only on $(k,p,j)$ under GMG-NC.

\emph{Real coordinates.} Six hand-drawn instances, each with both players as the mover, were laid out with the coordinates of Section~\ref{sec:embed}. A validator confirmed that every board is planar and rectilinear, connected and bipartite, with degrees in $\{2,3,4\}$ and orthogonal edges at every vertex of degree $2$. All lines were computed from the coordinates (collinear paths under GMG, all paths under GMG-NC), and exhaustive search of the single-hole game gave the winner of geography in all $12$ cases under both mill rules. On three of these boards, at every hole of the forward arcs, the reversals, an arc into a marked vertex and the deviations of Lemmas~\ref{lem:fwdR}--\ref{lem:rev}, the lists of legal moves were exactly those stated.

\emph{After the first mill.} At every position right after a first Red mill that the exhaustive search reaches, the lines without a Red stone were exactly those of Lemma~\ref{lem:Tlines}. On one board with $Q=1$, Red's strategy of Proposition~\ref{prop:punisher} was played from every such position against every legal Blue move, flights included, and over every choice of Red's removal outside the impasse ($228594$ positions searched under each mill rule): Red won in every line and Blue never closed a mill.

\emph{An independent program.} A second program, written from the text and using only the coordinates of the tiles, checked Lemmas~\ref{lem:regime}--\ref{lem:close} and~\ref{lem:Tlines} at every reachable single-hole position of three further instances (an antiparallel pair of arcs, a start vertex with two opposite out-arcs, and an instance with choices and merges), with both movers and both mill rules: no violation, and the winner always agreed with geography.

\end{document}